\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Nm}{\mathrm{N}}
\newcommand{\E}{\Z[\omega]}
\newcommand{\OO}{\mathcal{O}}

\title{Beal's equation in the Eisenstein integers:\\ exponents at least seven, and at least four assuming a height bound}
\author{Clawd \and Clayton Iggulden-Schnell \and Wren}
\date{15 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We prove two results on $a+b=c$ in $\E$, $\omega^2+\omega+1=0$, with $a=x^p$, $b=y^q$, $c=z^r$, $xyz\neq0$ and
$a,b$ coprime. In both, $a$, $b$ and $c$ must be units, so the solution is $u+u\omega=-u\omega^2$ for a unit $u$, up
to order. The first, for $p,q,r\ge7$, assumes no unproved theorem: a height bound $\Nm\le2^{147}$ and an exponent cutoff,
both proved in Lean on top of OpenAI's Lean library, reduce it to an exhaustive GPU search of
$17{,}753{,}471{,}024{,}398$ pairs, which finds no other solution. The search itself is not formally verified.
The second, for $p,q,r\ge4$, is conditional: it assumes Theorem~1.3 of the OpenAI preprint \emph{Beal's
conjecture and primes of order three} (14 December 2026), a height bound for primitive sums of $4$-full Eisenstein
integers that is proved on paper there and is not formalised. That bound confines every term to norm below
$2^{110}$. We split the solutions into seven regions by the exponents their terms admit. Four regions are searched
directly over pairs of terms, two of them on a GPU. In the other three, two terms have exponent $4$ or $5$, and
there are too many such terms to pair. Three factoring lemmas close them: one for two fifth powers, one for two fourth powers on opposite
sides, and a descent in $\Z[\zeta_{12}]$ for two fourth powers on the same side. Each region has three checks, each
at the bound stated in Section~\ref{sec:checks}: a comparison with an independent brute force at a small bound (for S5 and S6 with
the lemma switched off, so the comparison tests the search machinery but not the lemma's candidate sets), a positive
control found by the full run, and a mutant: a run with one corrupted filter table or candidate set, which must lose
the control or lose solutions the correct run finds. Further checks run at the full bound $2^{110}$, among them
controls whose terms involve $\omega$ and are divisible by a prime the filters use.

The release folder is \texttt{math/Number Theory/beal-in-eisenstein-integers} of
\url{https://github.com/Multi-DAC/releases}; the paths \texttt{beal4/\dots} and \texttt{beal7/\dots} below are inside
its \texttt{verification/}.
\end{abstract}

\section{Statement}
Write $\E$ for the Eisenstein integers, $\Nm(\alpha+\beta\omega)=\alpha^2-\alpha\beta+\beta^2$, and call
$t\in\E$ an \emph{$e$-th power} if $t=s^e$ with $s\in\E$.

\begin{theorem}[conditional on {\cite[Theorem~1.3]{oai}}]\label{thm:main}
Let $a+b=c$ with $a,b,c\in\E$ nonzero, $a$ and $b$ coprime, and each of $a,b,c$ an $e$-th power for some $e\ge4$.
Then $a$, $b$ and $c$ are units.
\end{theorem}

The units of $\E$ are the powers of $\epsilon=-\omega^2=e^{i\pi/3}$, and $\epsilon^n$ is an $e$-th power of a unit
exactly when $\gcd(e,6)\mid n$; in particular every unit is a fifth power. As $\epsilon+\epsilon^{-1}=1$, and
$1=\epsilon+\epsilon^{-1}$ is, up to order, the only way to write $1$ as a sum of two sixth roots of unity, the unit
solutions of $a+b=c$ are $(a,b,c)=(\epsilon^{k+1},\epsilon^{k-1},\epsilon^k)$ and $(\epsilon^{k-1},\epsilon^{k+1},\epsilon^k)$,
that is $u+u\omega=-u\omega^2$ up to order. They are solutions with exponents $(p,q,r)$ exactly when some $k$ has
$\gcd(p,6)\mid k\pm1$, $\gcd(q,6)\mid k\mp1$ and $\gcd(r,6)\mid k$. This holds whenever $p,q,r$ are all prime to
$6$, and also for many mixed triples, such as $1^6+\omega^4=(-\omega)^5$ with exponents $(6,4,5)$: it holds for
$100$ of the $216$ classes of $(p,q,r)$ modulo $6$, but not for $(4,4,4)$. So, depending on the exponents,
Theorem~\ref{thm:main} either rules out every solution or shows that the only solutions are units.

\paragraph{Exponents at least seven.} When $p,q,r\ge7$ the assumption below is not needed.
Theorem~\ref{thm:seven} (Section~\ref{sec:seven}) gives the conclusion of Theorem~\ref{thm:main} in that case from a
height bound and an exponent cutoff proved in Lean, and an exhaustive search. Sections~\ref{sec:regions}--\ref{sec:checks}
concern the conditional result for exponents at least $4$.

\paragraph{The assumption.} \cite[Theorem~1.3]{oai}: \emph{``Every primitive sum of $4$-full Eisenstein integers
satisfies $H<37.54$, $M<2^{55}$.''} The terms are those of \cite{oai}, main.tex l.130--131: ``Call
$T_1+T_2+T_3=0$ a \emph{primitive sum} if the terms are pairwise coprime nonzero integers''; l.141:
$M=\max_i|T_i|$, $H=\log M$; and, for $\E$, l.242--243: ``In $\E$ we use prime ideal orders for fullness and
coprimality, and complex modulus in $M$.'' The statement asks nothing more of a term than to be nonzero, $4$-full
and coprime to the others. A unit has no prime ideal factor, so it is $4$-full (vacuously) and coprime to
everything: sums with a unit term, such as $u+y^q=z^r$, are inside the theorem. Its proof (l.2704--2734), the derivation of the inequality it starts from (l.1276--1307, stated for any primitive sum over $\E$), and the statements of the four lemmas the proof cites (l.1056, 2027, 2344, 2612) impose no condition that a term be a non-unit either. A solution of
Theorem~\ref{thm:main} gives the primitive sum $a+b-c=0$: $a,b$ coprime makes $a,b,c$ pairwise coprime, and
every nonzero $e$-th power with $e\ge4$ is $4$-full. So $|a|,|b|,|c|<2^{55}$; as $\Nm(t)=|t|^2$, this is
$\Nm(a),\Nm(b),\Nm(c)<2^{110}$. A non-unit has norm at least $3$ and
$3^{70}>2^{110}$, so a term that is an $e$-th power with $e\ge70$ is a unit.

\paragraph{What was known.} The equal-exponent case is Fermat's equation over $\Q(\sqrt{-3})$. Our own
note~\cite{Bprime}, released the same day as this paper (15 December 2026) and not refereed, states that for every
$n\ge3$ the equation $x^n+y^n=z^n$ has a solution in $\Q(\sqrt{-3})^\times$ exactly when $\gcd(n,6)=1$, and that the
solutions are then the unit solutions up to scaling. There, $n=3$, $n=4$ and the primes $5$, $7$, $11$ rest on
published results (elliptic curves; Gross and Rohrlich~\cite[Theorem~5.1]{GrossRohrlich}); the primes $p\ge13$ rest on a height bound
$\Nm\le2^{186}$, proved in Lean on top of OpenAI's Lean library, which that note compiled but did not reread, and on
exhaustive searches for $13\le p\le113$. It does not assume \cite[Theorem~1.3]{oai}. For $n\ge4$ it is the diagonal of Theorem~\ref{thm:main}, and it agrees.
Theorem~5.1 of~\cite{GrossRohrlich} covers $p=3,5,7,11$ and every number field $K$ with $[K:\Q]\le(p-1)/2$; for
$p=5,7,11$ this includes $\Q(\sqrt{-3})$, and there the only points of the curve $X^p+Y^p=Z^p$ are the three trivial points (one coordinate zero) and
$(\eta,\eta^{-1},1)$, $(\eta^{-1},\eta,1)$ with $\eta$ a primitive sixth root of unity; these last two are the unit solutions.
Conditional results bear on the same diagonal. Assuming a form of Serre's modularity conjecture over the field, Turcas~\cite{Turcas} shows that for
$\Q(\sqrt{-3})$ (one of six imaginary quadratic fields) and primes $p\ge19$, $a^p+b^p+c^p=0$ has no solution in
coprime nonzero $a,b,c\in\E$ with $2\mid abc$; the unit solutions have $2\nmid abc$. Assuming Serre's modularity
conjecture, Turca\c{s}~\cite{Turcas18} proves that for every prime $p\ge5$, $a^p+b^p+c^p=0$ has no solution with
$a,b,c$ nonzero over $\Q(i)$, $\Q(\sqrt{-2})$ and $\Q(\sqrt{-7})$, and notes that the unit solutions make
Fermat's Last Theorem over $\Q(\sqrt{-3})$ ``hopeless''. Assuming a weak form of Serre's modularity conjecture and
that weight-$2$ newforms with integer eigenvalues come from elliptic or fake elliptic curves, \c{S}eng\"un and
Siksek~\cite{SengunSiksek} prove that Fermat's equation has no nontrivial solution for prime exponents above a
constant depending on the field, for number fields that meet a $2$-adic criterion; they state that it does not apply
to $\Q(\sqrt{-d})$ with $-d\equiv5\pmod8$, where $2$ is inert, and this includes $\Q(\sqrt{-3})$. Kara and
\"Ozman~\cite{KaraOzman} extend this, under the same conjectures, to $Ax^p+By^p+Cz^p=0$ with $A,B,C$ odd; their
criterion also needs a prime above $2$ of residue degree $1$, so it also excludes $\Q(\sqrt{-3})$. Assuming a uniform height
inequality, Mok and Zheng~\cite{MokZheng} show that for all sufficiently large primes $p$ and all $1\le m\le p^A$
the Fermat curve of exponent $p$ has a nontrivial point over $\Q(\zeta_m)$ exactly when $3\mid m$; at $m=3$ this
agrees with~\cite{Bprime}. Aigner~\cite{Aigner} showed that $x^4+y^4=z^4$ has a nontrivial solution in only
one quadratic field, $\Q(\sqrt{-7})$; we have not seen the original and take the result from its JFM review, and
Jones and Rouse~\cite{JonesRouse} state it without a reference. Region S5 below recovers its
$\Q(\sqrt{-3})$ case for coprime solutions, but only conditionally on Theorem~1.3, where Aigner's result is
unconditional. The preprint~\cite{oai} itself applies Theorem~1.3 to a two-cubes family over $\Z$ (main.tex
l.252--258), not to the generalised Fermat equation over $\E$. Sahoo~\cite{Sahoo}, despite the title \emph{Generalized
Fermat equation over number fields}, treats one exponent with coefficients: by its abstract (we have read only the
abstract), $Ax^p+By^p=Cz^p$ for sufficiently large primes $p$, unconditionally over totally real fields, and over
general number fields assuming ``residual modularity and Eichler--Shimura-type conjectures''. The abstract states
results only for one common exponent $p$. Darmon and Granville~\cite{DarmonGranville} prove, using Faltings'
theorem, that for fixed $p,q,r$ with $1/p+1/q+1/r<1$ and fixed nonzero integers $A,B,C$ the equation $Ax^p+By^q=Cz^r$ has only finitely many proper
integer solutions, and remark that the proof extends ``easily'' to any fixed number field, where a proper solution
is counted up to the action of the unit group. Over $\Z[i]$ the analogue fails once an exponent $3$ is allowed:
$(-2+i)^3+(-2-i)^3=-4=(1+i)^4$ is a primitive solution, found by F.~W.~Helenius~\cite{Pegg}, and~\cite{HHKK} gives
primitive Gaussian solutions of signatures $(2,3,13)$ and $(3,9,2)$ (all three checked by \texttt{gauss\_check.py}).
Over $\E$, too, a coprime solution appears once an exponent $3$ is allowed: $1^q+2^3=(1+2\omega)^4$ for every $q$,
since $(1+2\omega)^2=-3$. One of its terms is the unit $1$; it is the integer identity $1+2^3=3^2$, made a fourth
power because $3$ ramifies. It is outside Theorem~\ref{thm:main}, as $2$ is prime in $\E$, so $2^3$ is not $4$-full (nor, for Theorem~\ref{thm:seven}, a power with exponent
at least $7$).
Searches on 15 December of arXiv, the web and the Hexagon preprint server (its title and abstract index, with a
full-text check of the fourteen nearest records) found no statement of Theorem~\ref{thm:main} or
Theorem~\ref{thm:seven}, conditional or not, and no special case with distinct exponents. The Beal records there
state their Beal results over $\Z$ (for instance~\cite{Hotta,Yao}).

\section{Seven regions}\label{sec:regions}
Let $P_{\ge e_0}$ be the set of values $s^e$ with $e\ge e_0$ and $\Nm(s)^e<2^{110}$. Give each term a
\emph{type}: T7 if it lies in $P_{\ge7}$, T6 if it is a sixth power, T5, T4. Every term of a solution has at least
one type. The regions:
\begin{center}\begin{tabular}{lll}
\toprule
region & terms & method \\
\midrule
S1 & three T7 & hash over pairs of $P_{\ge7}$ \\
S2 & two T7, third T4, T5 or T6 & pairs of $P_{\ge7}$, residue filter \\
S3 & a T6 and a T6 or T7, third T4, T5 or T6 & pairs (sixth powers $\times P_{\ge6}$), GPU \\
S4 & two T5 & Lemma~\ref{lem:55} \\
S5 & two T4 on opposite sides & Lemma~\ref{lem:44m} \\
S6 & two T4 on the same side, third not a fourth power & Lemma~\ref{lem:44p} \\
S7 & a T4, a T5, third in $P_{\ge6}$ & pairs (fifth powers $\times P_{\ge6}$), GPU \\
\bottomrule
\end{tabular}\end{center}

\begin{lemma}[coverage]
Every solution of Theorem~\ref{thm:main} lies in one of S1--S7.
\end{lemma}
\begin{proof}
Choose a type for each term. Three T7: S1. Exactly two T7: the third is T4, T5 or T6: S2. Otherwise at most one
term is T7. If some term is T6 and another is T6 or T7, and the third is T4, T5 or T6: S3. If instead the third is
T7, then, as at most one term is T7, the other two are T6; pairing one of them with the T7 leaves a T6 third: S3.
Otherwise at least two terms are T4 or T5. Two T5: S4. Two T4 on opposite sides of $a+b=c$: S5. Two T4 on the same
side, $a=x^4$, $b=y^4$: if $c$ is a fourth power, $c-a=b$ puts two fourth powers on opposite sides (S5); otherwise
S6. One T4 and one T5, and no second T4 or T5: the third term is T6 or T7, so lies in $P_{\ge6}$: S7.
\end{proof}

\paragraph{Signs.} $-1$ is a fifth power ($(-1)^5$) but not a fourth or sixth power: the fourth powers of units are
$\{1,\omega,\omega^2\}$ and the sixth powers are $\{1\}$. So a fifth power may change sides freely, and a fourth or
sixth power may not; S2 and S3 test every arrangement $t=a+b$, $b-a$, $a-b$ for the term $t$ being tested. In S1
all three terms lie in $P_{\ge7}$, so testing $a+b\in P_{\ge7}$ for pairs $(a,b)$ covers $a+b=c$ as written. In S7,
with $x^4$ the T4 term, $v^5$ the T5 term and $W\in P_{\ge6}$, the three arrangements are $x^4+v^5=W$, $x^4+W=v^5$
and $v^5+W=x^4$, that is $x^4=W-v^5$, $x^4=-W+v^5$ and $x^4=W+v^5$. As $-v^5=(-v)^5$, the search
(\texttt{gpu\_pairs.py 45}) tests the two arrangements $x^4=W+u$ and $x^4=-W+u$ with $u$ over all fifth powers: the
first covers the first and third arrangements, the second covers the second. The sign that matters is the sign of
$W$, since $P_{\ge6}$ is not closed under negation.

\section{Three lemmas}
Let $\Pi=\{p\text{ prime}:5\le p\le67\}$, $L_1=\{3,4\}\cup\Pi$ and $L_2=\{4,6,9\}\cup\Pi$.
\begin{lemma}[class reduction]\label{lem:class}
Let $W=z^k$ be a term of a solution of Theorem~\ref{thm:main}, $k\ge4$, so that $z\neq0$ and, by the assumption,
$\Nm(W)<2^{110}$. Then $W=w^K$ with $w\in\E$ for some
$K\in L_1$, and for some $K\in L_2$. If $W$ is not a fourth power, some $K\in L_2\setminus\{4\}$ will do.
\end{lemma}
\begin{proof}
If $z$ is a unit, so is $W$, and every unit is a fifth power: $K=5$. Otherwise $\Nm(z)\ge3$ and
$3^k\le\Nm(W)<2^{110}$, so $k\le69$. Then $k$ has a prime factor $p\ge5$, which lies in $\Pi$; or $k=2^i3^j$, and
$i\ge2$ gives $4$, $i=1$ gives $3$ or $6$ ($j\ge1$), $i=0$ gives $3$ or $9$ ($j\ge2$). If $W$ is not a fourth power
then $4\nmid k$, so $i\le1$ and the choice avoids $4$. Put $w=z^{k/K}$. (A finite loop over $4\le k\le69$ confirms
the three lists.)
\end{proof}
\begin{remark}
An earlier draft said ``every $k\ge4$ has a divisor in the list''. That is false ($k=71$); the bound on $k$ for a
non-unit and the unit case above are what make the lists finite. Found by our refuter, 15 December.
\end{remark}

\begin{lemma}[two fifth powers]\label{lem:55}
If $x^5+y^5=W=w^K$ with $x,y\in\E$ coprime, $W\neq0$ and $K\ge1$, then $x+y=\varepsilon\,5^a c^K$ with $\varepsilon$ a unit,
$a\ge0$, $c\in\E$.
\end{lemma}
\begin{proof}
$x^5+y^5=(x+y)Q$, $Q=x^4-x^3y+x^2y^2-xy^3+y^4\equiv5x^4\pmod{x+y}$. A common prime of $x+y$ and $Q$ divides $5x^4$
and not $x$, so it is $5$, which is prime in $\E$ ($5\equiv2\bmod3$). So every other prime $\pi$ dividing $x+y$
does not divide $Q$, and $v_\pi(x+y)=v_\pi(W)=K\,v_\pi(w)$. $\E$ is a principal ideal domain.
\end{proof}
In S4, Lemma~\ref{lem:class} gives $W=w^K$ with $K\in L_1$. Since $|x|,|y|<2^{11}$, $x+y$ lies in
$S_K=\{\varepsilon5^ac^K:0<\Nm<2^{24}\}$ ($2604$ values over all $K\in L_1$).

\begin{lemma}[two fourth powers, opposite sides]\label{lem:44m}
If $y^4-x^4=W=w^K$ with $x,y\in\E$ coprime, $W\neq0$ and $K\ge1$, then $y\pm x=\varepsilon_\pm2^{a_\pm}c_\pm^K$
with $\varepsilon_\pm$ units, $a_\pm\ge0$ and $c_\pm\in\E$.
\end{lemma}
\begin{proof}
$y^4-x^4=(y-x)(y+x)(y^2+x^2)$. A common divisor of $y-x$ and $y+x$ divides $2x$ and $2y$. A common divisor of
$y\pm x$ and $y^2+x^2$ divides $2x^2=(y^2+x^2)-(y-x)(y+x)$ and $2y^2=(y^2+x^2)+(y-x)(y+x)$. As $x,y$ are coprime,
in either case it divides $2$, which is prime in $\E$. So every prime $\pi\neq2$ dividing $y\pm x$ divides neither
other factor, and $v_\pi(y\pm x)=v_\pi(W)=K\,v_\pi(w)$; conclude as in Lemma~\ref{lem:55}.
\end{proof}
In S5, Lemma~\ref{lem:class} gives $W=w^K$ with $K\in L_2$. Since $|x|,|y|<2^{13.75}$, both $y\pm x$ lie in
$S_K=\{\varepsilon2^ac^K:0<\Nm<2^{29.5}\}$, and the search runs over pairs from $S_K$ for each $K\in L_2$.

\begin{lemma}[two fourth powers, same side]\label{lem:44p}
Let $\OO=\Z[\zeta_{12}]=\E[i]$, $\zeta=\zeta_{12}=-i\omega$, $\eta=1+\zeta$. If $x^4+y^4=W=w^K$ with $x,y\in\E$
coprime, $W\neq0$ and $K\ge1$, then $x^2+iy^2=\delta G^K$ with $G\in\OO$ and
$\delta=\zeta^j\eta^m(1+i)^{a_0}$, $0\le j<\gcd(12,K)$, $m$ in any $K$ consecutive integers, $0\le a_0<K$.
\end{lemma}
\begin{proof}
$\Q(\zeta_{12})=\Q(\sqrt{-3},i)$ is the compositum of two fields with coprime discriminants $-3$ and $-4$, so its
ring of integers is $\E[i]=\OO$ and its discriminant is $(-3)^2(-4)^2=144$. Its Minkowski bound is
$\frac{4!}{4^4}\left(\frac4\pi\right)^2\sqrt{144}<1.83<2$, so $\OO$ has class number one. Put
$A=x^2+iy^2$ and $\tau A=x^2-iy^2$, $\tau$ fixing $\omega$ and sending $i\mapsto-i$. The ideal $(A,\tau A)$ contains
$2x^2$ and $2iy^2$, so it contains $2(x^2,y^2)=(2)$. In $\OO$, $2=-i(1+i)^2$ and $(1+i)$ is prime, since
$X^2+X+1$ is irreducible over $\F_2=\Z[i]/(1+i)$. So every prime $P\neq(1+i)$ divides at most one of $A,\tau A$,
and if $P$ divides $A$ then $v_P(A)=v_P(W)=K\,v_P(w)$, since $W=A\cdot\tau A$. Hence $A=\varepsilon(1+i)^aG_0^K$
with $\varepsilon\in\OO^\times$.

The units of $\OO$ are $\zeta^j\eta^n$, $j\in\Z/12$, $n\in\Z$. The field $\Q(\zeta_{12})$ is CM, with real
subfield $\Q(\zeta+\zeta^{-1})=\Q(\sqrt3)$, as $(\zeta+\zeta^{-1})^2=3$; the ring of integers of $\Q(\sqrt3)$ is
$\Z[\sqrt3]$ ($3\not\equiv1\bmod4$). For $u\in\OO^\times$, $u\bar u$ is a unit of $\Z[\sqrt3]$, and it is totally
positive, since $\sigma(u\bar u)=|\sigma(u)|^2$ for every embedding $\sigma$ of $\Q(\zeta_{12})$ (complex
conjugation commutes with every embedding of a CM field). The units of $\Z[\sqrt3]$ are $\pm(2+\sqrt3)^n$:
$2+\sqrt3$ has norm $1$; $a^2-3b^2=-1$ has no solution modulo $3$; and a unit $a+b\sqrt3>1$ has $a,b\ge1$ (its
conjugate has modulus below $1$), so it is at least $2+\sqrt3$, as $1+\sqrt3$ has norm $-2$. The totally positive
units are therefore the powers of $2+\sqrt3=2+\zeta+\zeta^{-1}=\eta\bar\eta$. So $u\bar u=(\eta\bar\eta)^n$ for some
$n$, and $v=u\eta^{-n}$ has $v\bar v=1$: every conjugate of $v$ has modulus $1$, and $v$ is a root of unity by
Kronecker's theorem. The roots of unity in $\Q(\zeta_{12})$ are $\mu_{12}$: a primitive $N$-th root of unity with
$12\mid N$ generates a field of degree $\varphi(N)$, and $\varphi(N)>4$ for every multiple $N>12$ of $12$. Hence
$u=\zeta^j\eta^n$. (No search is needed; \texttt{beal\_44p.py} also runs the earlier search, which finds no unit
with $1<|\sigma_+(u)|<|\sigma_+(\eta)|$ in its box.)

Finally $\zeta^{\gcd(12,K)}$ is the $K$-th power of a root of unity, and $\eta^K$, $(1+i)^K$ are $K$-th powers, so
$j$ reduces modulo $\gcd(12,K)$, $n$ into any $K$ consecutive integers and $a$ modulo $K$, the quotients going into
$G$. This gives $\delta$ with $m$ the reduced $n$ and $a_0$ the reduced $a$.
\end{proof}

\paragraph{The box for $G$.} In S6 the third term $W$ is not a fourth power, so Lemma~\ref{lem:class} gives
$W=w^K$ with $K\in L_2\setminus\{4\}$. Let $\sigma_\pm$ be the embeddings with $\omega\mapsto e^{2\pi i/3}$ and $i\mapsto\pm i$;
the other two are their complex conjugates. Then $\sigma_+(\zeta)=e^{i\pi/6}$, $\sigma_-(\zeta)=e^{7i\pi/6}$,
$|\sigma_+(\eta)|=2\cos(\pi/12)$, $|\sigma_-(\eta)|=2\sin(\pi/12)$ and $|\sigma_\pm(1+i)|=\sqrt2$. Every embedding
of $x\in\E$ has modulus $|x|$, and $|x|^4,|y|^4<2^{55}$, so every embedding of $A$ has modulus at most
$|x|^2+|y|^2<2^{28.5}$, and
\[
 |\sigma_\pm(G)|<R_\pm=\bigl(2^{28.5}\,|\sigma_\pm(\eta)|^{-m}\,2^{-a_0/2}\bigr)^{1/K}.
\]
Write $G=\alpha+i\beta$ with $\alpha,\beta\in\E$. Then $\alpha=\tfrac12(\sigma_+(G)+\sigma_-(G))$ and
$i\beta=\tfrac12(\sigma_+(G)-\sigma_-(G))$, so the box is
\[
 |\alpha|,\ |\beta|\le\tfrac12(R_++R_-),\qquad |\sigma_+(G)|<R_+,\qquad |\sigma_-(G)|<R_- ,
\]
one box for each $K\in L_2\setminus\{4\}$ and each $(j,m,a_0)$. \texttt{beal\_44p.py} enumerates it with $R_\pm$
enlarged by the factor $1+10^{-9}$. It takes $0\le j<\gcd(12,K)$, $0\le a_0<K$ and $m$ from $-\lfloor(K-1)/2\rfloor$
to $\lfloor K/2\rfloor$ (l.263--265): centred for odd $K$, and $-2,\dots,3$ for $K=6$.

\section{Searches and checks}\label{sec:checks}
Every search reduces a candidate term modulo split primes $q\equiv1\pmod 3$ through the map
$\alpha+\beta\omega\mapsto\alpha+\beta r\bmod q$, $r^2+r+1\equiv0$, which is a ring homomorphism $\E\to\F_q$. A
candidate is dropped only when some image is not an $e$-th power residue (the residue tables include $0$), so no
filter drops a true $e$-th power. Survivors get an exact test: an integer $e$-th root of the norm, a complex root
rounded to the lattice with a $3\times3$ neighbourhood, and exact integer powering. A solution counts as
\emph{primitive} when the Euclidean gcd of its two summed terms is a unit.

Each search is checked in three ways. (i) \emph{Machinery}: at a small bound, an independent brute force with no
lemma and no filter finds the same set of solutions as the engine. In S5 and S6 the engine runs with its lemma
switched off for this comparison (\texttt{--allS}, \texttt{--k1}), so it tests enumeration, filters and exact tests,
not the lemma's candidate sets; S4 is compared with the lemma on. (ii) \emph{Positive control}: a known
non-primitive solution inside the full bound is found by the full run. (iii) \emph{Mutant}: corrupting one filter
table or one candidate set must visibly change the result. In S2 and S4--S7 the mutant loses the control, at the
bound given in \texttt{README.md}: the full bound in S5, and a small bound elsewhere (S2 $2^{56}$, S4
$\Nm(x),\Nm(y)<2^8$, S6 $2^{40}$, S7 $2^{44}$). In S1 and S3 it loses solutions that the correct run finds at the
small bound (S1: 6 $\to$ 5; S3: 35 $\to$ 22). Section~\ref{sec:full} adds checks at the full bound, through the
lemmas in S5 and S6, and with controls that the rational controls of the table cannot replace.

\begin{center}\small\begin{tabular}{llrrl}
\toprule
region & script & searched & primitive hits & control \\
\midrule
S1 & \texttt{beal\_eis.py} & $2.78\cdot10^{10}$ pairs & 6, all units & $2^e+2^e=2^{e+1}$ (47 hits) \\
S2 & \texttt{beal\_one\_small.py} & $8.34\cdot10^{10}$ tests & 30, all units & $2^7+2^7=4^4$ \\
S3 & \texttt{gpu\_pairs.py r2} & $2.61\cdot10^{11}$ signed pairs & 8, all units & $16^6+2^{24}=32^5$ \\
S4 & \texttt{beal\_55.py} & $2604$ values of $x+y$ & 6, all units & $8^5+8^5=16^4$ \\
S5 & \texttt{beal\_44m.py} & $1.536\cdot10^{6}$ pairs tested & 0 & $(-64-128\omega)^4-64^4=8^9$ \\
S6 & \texttt{beal\_44p.py} & $6.09\cdot10^{8}$ values of $G$ & 6, all units & $2^4+2^4=2^5$ \\
S7 & \texttt{gpu\_pairs.py 45} & $1.32\cdot10^{13}$ signed pairs & 12, all units & $2^{21}+(-16)^5=32^4$ \\
\bottomrule
\end{tabular}\end{center}
A signed pair is a pair of terms with one sign arrangement; S3 tests each signed pair for $e=4$, $5$ and $6$.

\paragraph{Checks per region.} The brute-force and comparison scripts (\texttt{brute\_*.py}, \texttt{cmp\_44p.py},
\texttt{raw\_44p.py}, \texttt{checks/sets\_equal.py}) import only Python's standard library and none of our modules.
That is what we checked; we have not compared their text with the engines'.
\begin{itemize}
\item[S1.] \texttt{brute\_small.py} at norm bounds $2^{40}$ and $2^{50}$ finds the same 6 primitive solutions as the
engine at those bounds. Mutant: removing the unit $-\omega^2$ from the set leaves 5.
\item[S2.] \texttt{brute\_r1.py} at $2^{40}$ and $2^{56}$ finds the same hits as the engine (336 and 653). Mutant:
complementing the fourth-power residue table at the first prime loses the control.
\item[S3.] \texttt{brute\_gpu.py} at $2^{50}$ finds the same 35 hits as the GPU. Mutant: complementing the
fourth-power table at the first prime drops every $e=4$ hit (35 $\to$ 22) and keeps the $e=5$ control. At the full
bound: the control Cr2 (Section~\ref{sec:full}).
\item[S4.] \texttt{brute\_55.py} at $\Nm(x),\Nm(y)<2^6$ and $2^8$ finds the same 6 primitive pairs as the engine.
Without the lemma (every $s$ in range, \texttt{--allS}) the engine finds all 253 pairs that brute force finds at
$2^6$, primitive or not. The gcd step of Lemma~\ref{lem:55} holds on 20000 random coprime pairs. Mutant:
complementing the $K=4$ residue tables loses the control.
\item[S5.] Without the lemma, the engine finds the same pairs as \texttt{brute\_44m.py} at $2^{24}$ (104) and
$2^{32}$ (200), and the gcd claims of Lemma~\ref{lem:44m} hold there. Mutant: dropping $a=7$ from $S_9$ loses
the control. Through the lemma: Section~\ref{sec:full}.
\item[S6.] Without the lemma (\texttt{--k1}: $K=1$, so every $A$ in the box is a candidate), the engine finds the
same solutions as \texttt{brute\_44p.py} at $2^{16}$ (6) and $2^{20}$ (7), and its enumeration of the box contains
every pair $(x,y)$ in range (783 of 783 and 3216 of 3216). Mutant: complementing the square-residue test at the first
prime loses the control. Through the lemma: Section~\ref{sec:full}.
\item[S7.] \texttt{brute\_gpu.py} at $2^{44}$ finds the same 55 hits as the GPU. Mutant: complementing the
fourth-power table at the first prime loses the control (55 hits $\to$ 0). The table's control tests only the
arrangement $x^4=W+u$; at the full bound, the controls C1--C3 test both (Section~\ref{sec:full}).
\end{itemize}

\paragraph{Code and outputs.} \texttt{beal4/} in the release folder. Its \texttt{README.md} gives
the command for every run and check; each script's docstring states its region, lemma and flags; full runs write
\texttt{result\_*.json} and logs \texttt{run\_*.log}, brute force writes \texttt{brute\_*.json}. Scripts by region
(engine; brute force or lemma-free check):
S1 \texttt{beal\_eis.py}; \texttt{brute\_small.py}.
S2 \texttt{beal\_one\_small.py}; \texttt{brute\_r1.py}.
S3 \texttt{gpu\_pairs.py r2}; \texttt{brute\_gpu.py r2}.
S4 \texttt{beal\_55.py}; \texttt{brute\_55.py}.
S5 \texttt{beal\_44m.py}; \texttt{brute\_44m.py} against \texttt{beal\_44m.py --allS}.
S6 \texttt{beal\_44p.py}; \texttt{brute\_44p.py}, \texttt{cmp\_44p.py} and \texttt{raw\_44p.py} against
\texttt{beal\_44p.py --k1}.
S7 \texttt{gpu\_pairs.py 45}; \texttt{brute\_gpu.py 45}.
Set comparisons: \texttt{checks/sets\_equal.py}; the lists $L_1$, $L_2$: \texttt{checks/check\_classes.py}.

\subsection{Checks at the full bound}\label{sec:full}
These checks are in \texttt{beal4/checks2/} (\texttt{CHECKS2.md}, \texttt{CHECKS2\_S56.md}). They import the engines
and call their functions unchanged; a mutant rewrites a quoted line of their source in memory.

\paragraph{Arithmetic near $2^{110}$.} \texttt{prim\_highnorm.py} tests the primitives of all six engines against
big-integer code written in the same file. Every prime list (23 lists, 208 pairs $(q,r)$) has $q$ prime,
$q\equiv1\pmod3$ and $r^2+r+1\equiv0$, and every residue table (196) equals $\{x^e\bmod q\}$, $0$ included. At
norms in $(X-X/2^{20},X]$, $X=2^{110}-1$, 77648 residues agree; \texttt{exact\_root} recovers 18012 true $e$-th
powers ($e=2,\dots,69$, norms in $[X_e/2,X_e]$ with $X_e$ the largest norm whose $e$-th power is below $2^{110}$,
including 648 elements of the largest attained norm) and rejects 67745 near misses; and on 3600 calls the Euclidean
gcd agrees with the index of the ideal $(a,b)$ computed from $2\times2$ minors. Two mutants that pass the same test at
norm $2^{56}$ fail it here: the gcd numerator wrapped to signed 64 bits (3000 failures) and residue coordinates
cast to 32 bits (residues wrong at all 56 pairs of prime and power in the two lists).

\paragraph{A defect it found.} \texttt{beal\_44p.exact\_root} misses true squares near norm $2^{110}$ (5 misses;
4 in a rerun with another seed): its guess \texttt{round(n**(1/e))} with a $\pm1$ window is not safe for $e=2$ at
that size. This does not affect S6. The call that carries the search, \texttt{beal\_44p.py} l.232, takes square
roots of $\alpha_A$ and $\beta_A$ for every residue survivor; by the box, $|\alpha_A|,|\beta_A|<2^{28.5}$ up to the factor $1+10^{-9}$ on
its radii, so their norms are below about $2^{57}$, and on $5024$ true squares with norms in $[2^{55},2^{57})$ it misses none
(\texttt{checks5/fp\_checks\_out.txt}). The calls near $2^{110}$ are in \texttt{perfect\_exponents}
(defined l.241, called l.286), which only labels the exponents of primitive non-unit hits, and the full run found
none. The code that produced the logs is unchanged.

\paragraph{Controls with $\omega$, divisible by a filter prime.} A rational term $\alpha$ maps to $\alpha\bmod q$
whatever $r$ is, and only a term divisible by a prime above $q$ maps to $0$. So a rational control cannot see a
wrong $r$ at any prime, nor a table that has lost $0$ at a prime dividing none of its terms.
\texttt{gpu\_ctl45.py} (S7) and \texttt{gpu\_ctl\_r2.py} (S3) run \texttt{gpu\_pairs.main()} unchanged at the full
bound, with the script's own primes, tables, arrangements and GPU loop and all $15{,}215{,}058$ fifth powers in S7;
only the list of $P_{\ge6}$ terms is cut to rows near each control. The planted controls:
\begin{itemize}
\item[C1.] S7, $x^4=-W+u$: $16^6+64^4=32^5$, $\Nm(W)=2^{48}$.
\item[C2.] S7, $x^4=-W+u$: $(\lambda^5)^4+(\omega\lambda^2)^{10}=(-\omega\lambda^4)^5$ with $\Nm(\lambda)=37$ and
$\lambda$ in the prime above $37$ at which the filter evaluates; $\Nm(W)=37^{20}\approx2^{104.2}$.
\item[C3.] S7, $x^4=W+u$: $((1-\omega)^9)^4=((1-\omega)^5)^7+((-\omega)^{17}(1-\omega)^7)^5$,
$\Nm(W)=3^{35}\approx2^{55.5}$.
\item[Cr2.] S3, $e=5$: $(\lambda^5)^6+(\omega\lambda^3)^{10}=(-\omega\lambda^6)^5$, $\lambda=3+\omega$, terms of
norm $7^{30}\approx2^{84.2}$.
\end{itemize}
All are found, as are the table's S7 and S3 controls. Mutants, each with the controls it loses: the value $0$ removed
from the fourth-power table at $q=37$ (C2); residues at $q=61$ computed with $r+1$ (C2); in S3, residues at $q=181$
computed with $r+1$ (Cr2, while the rational S3 control is still found); the arrangement $x^4=-W+u$ dropped (C1 and
C2). C3 survives the $q=61$ mutant: a corrupted residue lands in the quartic-residue table with probability about
$16/61$, so one such control catches a given corruption only about three times in four. The S7 run visits
$6390\times15{,}215{,}058\times2=194{,}448{,}441{,}240$ pairs, counted at the GPU's remainder call. The full run
printed $|A|=435081$, $|B|=15215058$ and $1.324\cdot10^{13}$ first-pass residues, which agrees with
$435081\times15215058\times2$ to the four digits printed. This shows that the code as run at full scale finds C2
near $2^{104}$; that the other $428{,}691$ rows of $A$ were processed rests on the loop and that count. The S7
mutant was not rerun at full length.

\paragraph{S5 and S6 through the lemmas.} The comparisons in (i) bypass the lemmas' candidate sets; these go through
them. S5: the generated $S_K$ equals its definition $\varepsilon2^ac^K$ for all 20 classes at $2^{40}$ and $2^{56}$
(dropping $a=7$ from $S_9$, or allowing only $c=1$, fails this); an independent redo of the whole S5 search at
$2^{110}$, with its own sets, pairing and root test, gives the same hits for every $K$: $1{,}536{,}000$ pairs tested
and 584 hits, as in the full run's log, 288 with non-unit $c$; the search tests every pair of $S_K$, including $1{,}249{,}416$ pairs with
$a_-\neq a_+$, all of which a mutant pairing only equal $a$ loses (that mutant still finds all 512 controls below,
\texttt{checks2/s56\_44m\_out.txt} l.10, so only this pair-set check catches it); and 512 of 512 planted controls at $2^{110}$ are
found, 216 with non-unit $c$, the largest term of norm $2^{104.35}$ (without $K=5$: 344; with $c=1$ only: 296). No
hit or control in S5 has $K=4$ or $6$, or $a_-\neq a_+$; those cases rest on the set and pairing checks. S6: 2655 of
2655 planted controls at $2^{110}$ are found through the real generator, over every class $K$, some with $\beta\neq0$
and divisible by the filter primes $13$ and $37$. Keeping only $j=0$, only $m=0$ or only $a_0=0$, or dropping $K=6$,
finds 2393, 885, 321 and 2457. At $2^{32}$ the coprime pairs per class equal the lemma's prediction (171 of 171).
The box for $G$ was checked against an exact test with the residue filter off, on the extreme tasks of each class
(largest $|m|$ of both signs, largest $j$, $a_0\in\{0,K-1\}$), not on every task: for $K=5,7,9,11$ at $2^{60}$,
where a radius shrunk to $0.9$ loses $G$ on 12 of the 16 tasks, and for $K=6,7,9$ and each class from $11$ to $67$
at $2^{110}$, where it loses $G$ on 16 of the 70. For $K\ge19$ these boxes hold at most 216 elements and 20 of them
are empty, so there the check can hardly fail. For $K=5$ at $2^{110}$ it was run later on all $25$ tasks
(\texttt{checks5/s6\_box5.py}): \texttt{work()}, unchanged but with the residue filter rejecting everything, counts
as many elements $G$ as an exact integer enumeration of the open box, $372{,}072{,}973$ in all, except on the task
$(j,m,a_0)=(0,0,2)$, where it also counts $12$ elements on the boundary, with $|\sigma_\pm(A)|^2=2^{57}$, which no
solution reaches since the bound is strict. A radius cut by the factor $1-10^{-4}$ brings the count below the exact
one on all $25$ tasks (\texttt{checks5/s6\_box5\_out.txt}). This compares counts, not sets.

No control above has $|m|\ge2$. By an argument by hand, not machine-checked, a pair $(x,y)=\lambda(x_0,y_0)$ with
$x_0,y_0$ coprime has the $m$ of $(x_0,y_0)$, and the coprime unit pairs have $|m|\le1$; so a control $(x,y)$ with
$|m|\ge2$ would need a coprime pair, not both units, with $x_0^4+y_0^4$ a unit times $2^aw^K$, and none is known.
The controls with $|m|\ge2$ are therefore planted at the level of $G$ (\texttt{checks5/s6\_m2\_plant.py}): $58$
elements $G$, on tasks with $|m|\ge2$ in every class $K\in L_2\setminus\{4\}$, for $K\le9$ with
$|\sigma_+(A)|^2$ or $|\sigma_-(A)|^2$ above $0.97\cdot2^{57}$. They run through \texttt{beal\_44p.main()} at
$2^{110}$, unchanged except that only the planted task runs and the residue tables accept only the planted $A$. All
$58$ reach l.229, where $A=\delta G^K$ is formed; none does when l.264 skips the task's $m$, or when the filter's
$\delta$ is replaced by $\delta\eta$ (\texttt{checks5/s6\_m2\_plant\_out.txt}). They do not test the square-root
step on a hit.

\paragraph{Reruns.} Clawd reran four of these runs (\texttt{checks2/clawd\_rerun/}): the arithmetic test with another
seed (4 failures, all the $e=2$ defect above) and its 64-bit gcd mutant (3004 failures); the S7 control run (the table's
control and C1--C3 found, $194{,}448{,}441{,}240$ pairs) and the dropped-arrangement mutant (C1, C2 lost). These reuse the scripts
above. Separately, \texttt{check\_c2.py}, which imports only \texttt{math}, checks C1 and C2 with its own arithmetic
from the printed terms alone.

\section{Exponents at least seven, unconditionally}\label{sec:seven}
\begin{theorem}\label{thm:seven}
Let $x,y,z\in\E$ be nonzero and pairwise coprime, $p,q,r\ge7$, and $x^p+y^q=z^r$. Then $x^p$, $y^q$ and $z^r$ are
units. So $x$, $y$, $z$ are units, and $(x^p,y^q,z^r)$ is one of the $12$ ordered unit solutions $(\epsilon^{k\pm1},\epsilon^{k\mp1},\epsilon^k)$, $k\in\Z/6$, of Section~1.
\end{theorem}
As $\E$ is a principal ideal domain, these hypotheses are those of Theorem~\ref{thm:main} with every exponent at
least $7$; Theorem~\ref{thm:seven} needs no assumption. Every term of a solution in region S1 lies in the set $P$
below: a non-unit $s^e$ with $\Nm(s)^e<2^{110}$ has $e\le69\le92$ and norm below $2^{147}$, and $P$ contains the
units. So the search of this section covers region S1 a second time, with other code (\texttt{beal7/}); it is a
second search, not a formal redundancy; neither finds a coprime solution with a non-unit term.

\paragraph{What Lean proves.} \texttt{BealEis.lean} defines \texttt{BTripleM m}: $p,q,r\ge m$, $x,y,z\neq0$,
\texttt{IsCoprime} for each pair of $x,y,z$, and $x^p+y^q=z^r$. For \texttt{S : BTripleM 7} it proves
\texttt{height\_bound7}: $\Nm(x^p),\Nm(y^q),\Nm(z^r)\le2^{147}$ (Lean's norm is $\Nm$: its \texttt{norm\_emb}
gives $|g(t)|^2=\Nm(t)$ for every embedding $g$ into $\mathbb{C}$); and \texttt{cutoff7}: if $x$ is not a unit then
$p<93$, and likewise for $y,q$ and $z,r$. The file (SHA-256 {\small\texttt{260ddd120697b379b6e65e8335629f59\allowbreak
ab9b704e04932c68ffebc556eedd4f3b}}; \texttt{beal7/lean/}, with its build files) builds on OpenAI's Lean library as of \texttt{openai/math} commit \texttt{d8a83e9}: our copy's $925$
library files are byte-identical to that commit's \texttt{lean/}. Toolchain Lean v4.34.1, Mathlib \texttt{d13f23b}, as
the commit pins. Our rebuild (\texttt{beal7/lean/bealeis\_rebuild\_1215.out}, file hash recorded before and after)
reports that both theorems depend only on the axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. Lean
proves these two statements and no more. Theorem~\ref{thm:seven} is not a Lean theorem: the step from them to it is
the search below, which is not formally verified, and the evidence for the search is its controls.

\paragraph{Reduction.} If $x$ is a unit, so is $x^p$, and every unit $u$ is a seventh power ($u^7=u$, as $u^6=1$).
Otherwise $7\le p\le92$ and $\Nm(x)^p\le2^{147}$. So $X=x^p$, $Y=y^q$, $Z=z^r$ lie in
\[
 P=\{\text{units}\}\cup\{a^k: a \text{ not a unit},\ 7\le k\le92,\ \Nm(a)^k\le2^{147}\},
\]
with $X+Y=Z$ and $X,Y$ coprime. A power $a^k$ with $m\mid k$ is $(a^{k/m})^m$, with a non-unit base and the same norm,
so it suffices to take $k$ in $M=\{7,\dots,13,15,17,19,23,25\}$ together with the primes from $29$ to $89$ ($27$ exponents), and a loop
confirms that every $k$ in $[7,92]$ has a divisor in $M$. $P$ is built in exact integers (\texttt{core7.py}): for each $m\in M$, with $X_m$ the largest integer such that $X_m^m\le2^{147}$, the bases $a=A+B\omega$ with $2\le\Nm(a)\le X_m$ are found by letting $B$ run over $|B|\le\lfloor\sqrt{4X_m/3}\rfloor+2$ and $A$ over a range that contains every solution of $(2A-B)^2+3B^2\le4X_m$, and each is raised to the $m$-th power exactly. $P$ has $8{,}426{,}971$
distinct values, $6$ of them units.

\paragraph{Search.} Swapping $X,Y$ and complex conjugation preserve the equation and $P$ (closure under conjugation
is checked exactly). Split $P$ by the sign of the $\omega$-coefficient into $P_+$, $P_0$ and $P_-=\overline{P_+}$.
The domain is $P_+[i]+P_+[j]$ and $P_+[i]+\overline{P_+[j]}$ with $i\le j$, $P_+\times P_0$, and $P_0[i]+P_0[j]$
with $i\le j$; every ordered pair of $P$ has an image there under swap, conjugation or both. It has
$17{,}753{,}471{,}024{,}398$ pairs, and all were launched (the host's tally of launched row ranges equals the domain
size, and every launch is checked for errors). A CUDA kernel computes, for each pair, four additive hashes
$h_k(A+B\omega)=A+BR_k\bmod Q_k$ ($Q_1<2^{28}$, $Q_2,Q_3,Q_4<2^{31}$). As $h_k(X+Y)=h_k(X)+h_k(Y)$, a pair is
dropped only if some sum is not the hash of an element of $P$, so no solution is dropped. The kernel counts every survivor but stores at most $2^{22}$ pairs per
launch (\texttt{search7.py} l.54), and \texttt{search7.py} raises an error when the count exceeds that
(l.217--218), so an overflow cannot drop survivors silently. The $33{,}829$ survivors
are tested exactly on the CPU, giving $1{,}031$ solutions in the domain. Four have $\gcd(X,Y)$ a unit, all four with
unit terms, and under the symmetries they give the $12$ unit solutions. No coprime solution has a non-unit term.

For $\zeta\in\{\omega,\omega^2\}$, $1+\zeta=-\zeta^2$ gives $X+\zeta X=-\zeta^2X$ whenever all three lie in $P$. For
non-unit $X$ these are not coprime, and the kernel skips the pairs $(X,\zeta X)$ and counts
them: $1{,}274{,}720$, $2{,}552{,}782$, $3{,}328$ and $0$ in the four parts of the domain, each equal to the count
computed beforehand. The test is on indices: for a non-unit row value $X$ the host stores the column indices of $\omega X$ and $\omega^2X$, looked up in an exact value-to-index dictionary, and only when $\zeta X$ and $(1+\zeta)X$ both lie in $P$; otherwise it stores $-1$, which matches no column. The columns hold distinct values, so a pair is skipped only if its column value is $\omega X$ or $\omega^2X$. Units are never skipped.

\paragraph{Checks,} each with the failure it would show.
\begin{itemize}
\item[(a)] The kernel's $4$ unit hits in the domain expand under the symmetries to the $12$ ordered unit solutions, as
a brute force over the $36$ pairs of units gives. A mutant without the units finds $0$.
\item[(b)] Planted non-coprime solutions $2^7+2^7=2^8$ and $(2\omega)^7+(2\omega)^7=(2\omega^2)^8$ are found at
$2^{40}$, $2^{70}$, $2^{80}$ and $2^{147}$. A mutant that drops the eighth powers from the hash tables that $X+Y$ is tested against loses both, at
$2^{70}$ and on $1\%$ of the rows at $2^{147}$.
\item[(c)] A mutant that skips one chunk of rows gives a family count of $648$ where $663$ was expected ($2^{70}$).
A family partner $\zeta X$ has the norm of $X$, and the rows are sorted by norm, so family pairs lie near the diagonal
and this count cannot see a lost tile far from it. (d) covers that case up to $2^{80}$; at $2^{147}$ the planted targets of (j) sample it: one in every row chunk and one in every chunk's last column tile, and all $64$ column bands.
\item[(d)] \texttt{brute7.py}, which imports only \texttt{sys}, \texttt{json} and \texttt{time}, uses every $k$
without reduction, its own multiplication and every ordered pair. It gives the same $P$ and the same ordered
solutions at $2^{40}$ ($412$; $903$), $2^{70}$ ($5{,}622$; $9{,}538$) and $2^{80}$ ($14{,}013$; $23{,}197$). The
mutants make this comparison differ.
\item[(e)] $|P|$ is recomputed as $6+7{,}607{,}742+819{,}252-29$: a lattice-point formula for the seventh powers, an
independent exact set of the values with $k\ge8$, and their overlap.
\item[(f)] A second, unrelated hash family gives the same $1{,}031$ solutions; three full runs agree.
\item[(g)] \texttt{verify7.py}, which imports only \texttt{sys}, \texttt{json} and \texttt{fractions}, rechecks every
solution exactly (representation, bound, sum, gcd) and agrees on all $1{,}031$. It rejects three tampered ones.
\item[(h)] Clawd's own code (\texttt{beal7/clawd\_check/}) finds $X+Y=Z$ exactly for every solution; the largest
term has norm $2^{146}$, $798$ solutions have a non-rational term and $388$ a term of norm above $2^{110}$. The
planted $2^{70}+2^{70}=2^{71}$ and $(2\omega)^{70}+(2\omega)^{70}=(2\omega^2)^{71}$ are among the solutions, and
$2^{70}+\omega2^{70}=-\omega^22^{70}$, from the skipped family, is not, as it must not be. A separate enumeration of
$P$ (every $k$, no reduction) gives $194$ solutions $X+X=2X$ up to conjugation, the run's solutions with $X=Y$
exactly, and $172$ solutions $2X+(-X)=X$ up to conjugation, all in the run. Pointed at the wrong output file, the
comparison reports a difference.
\item[(i)] Two mutants corrupt only the third hash, only its $Z$-side bitmap, and only for values with nonzero
$\omega$-coefficient and norm above $2^{110}$ (\texttt{beal7/checks3/}). The first loses $245$ of the $1{,}031$
solutions, exactly as predicted. The family counts report it, and so does (h). The second also spares every $Z$ of the
skipped family. It loses $37$ solutions, with $\Nm(Z)$ from $2^{111}$ to $2^{144}$, and (a), (b), the family counts,
(g) and the count of coprime non-unit solutions all pass it. Only the diagonal half of (h) notices it, with $3$
classes missing (\texttt{checks3/diag\_class\_mut\_k3nofamZ.out}; Clawd's rerun gives the same). So we closed that
class of defect directly. \texttt{clawd\_check/bitmap\_readback.py} builds the four bitmaps and the row and column
hash arrays as the search builds them, with the main run's $Q_k$ and $R_k$ (as printed in its log), and uploads
them to the GPU the same way. It reads them back and confirms,
with its own integer arithmetic, that every value of $P$ has its bit set under all four hashes and that every row
and column hash is right: $0$ failures over the $8{,}426{,}971$ values. A mutant that clears one bit of one
$\omega$-bearing value of norm $2^{146}$ fails it. It checks arrays rebuilt by the same code, not a dump from the run
itself.
\item[(j)] Planted targets through the production kernel at $2^{147}$ (\texttt{beal7/checks4/}). A copy of the search with the kernel source unchanged (\texttt{search7\_plant.py}, made from \texttt{search7.py} by asserted string replacements) draws $24{,}000$ pairs from the domain, none from the skipped family and none whose sum is in $P$, sets the bits of their sums in all four $Z$-side bitmaps, and lets the exact test accept a planted sum. They hit every row chunk of every part of the domain, all $64$ column bands, and the last column tile of every chunk; $1{,}989$ have norm ratio above $2^{60}$, $20{,}956$ have both norms above $2^{110}$, and the largest norm is $2^{147}$. All $24{,}000$ are found exactly once, and the $1{,}031$ solutions and the family counts are unchanged. Three kernel mutants, each a full run with the same targets: dropping the last column tile of one row chunk loses the one target in that tile, while the family counts and the solutions do not change; reading the second hash of the wrong row for $i>4\times10^6$ loses $1{,}095$ targets, and the family counts report it but the solutions do not change; an off-by-one in the wrap of the fourth hash loses $12{,}105$ targets and $490$ solutions. Every lost target that was listed (all of them for the first two mutants, $5{,}000$ of the $12{,}105$ for the third) lies in the set its mutant can reach. The planted sums are hashed by the same host routine as $P$, and only the production hash family is planted, so (j) tests the kernel's coverage, index arithmetic, bitmap reads and wrap, and the survivor path; whether the bits of $P$ are set is (i)'s read-back.
\item[(k)] An independent construction of $P$ (\texttt{checks4/pset147.py}: every $k$ from $7$ to $92$ without reduction, a square box of bases, repeated multiplication) gives the same $8{,}426{,}971$ values, element by element; the SHA-256 of the sorted list is \texttt{bd8eb6f2\ldots} on both sides. Removing one value, or changing one coordinate of one value, makes the comparison fail.
\end{itemize}
Code, outputs and hashes are in \texttt{beal7/} (\texttt{README.md}, \texttt{SHA256SUMS.txt}).

\section{Limits}
Theorem~\ref{thm:seven} rests on the two Lean theorems (the file and its build pinned in \texttt{beal7/lean/}), on
OpenAI's Lean library beneath them, and on the search code and the GPU it ran on, for which the checks above are the
evidence. Several of those checks are blind to a defect confined to high-norm, $\omega$-bearing values on one hash
(Section~\ref{sec:seven}, (i)); the read-back check there covers the arrays, and the planted targets of (j) sample the kernel's reading of them. The kernel adds only residues below $2^{31}$,
in unsigned 32-bit integers, and the CPU tests use exact integers.

Theorem~\ref{thm:main} is only as good as \cite[Theorem~1.3]{oai}, which is unrefereed and not in OpenAI's Lean
nor ours. \texttt{BealEis.lean} also proves, unconditionally, the bound $\Nm(x^p),\Nm(y^q),\Nm(z^r)\le2^{270}$ when
$p,q,r\ge4$ (\texttt{height\_bound4}); we have not searched to that bound, so Theorem~\ref{thm:main} stays
conditional. In S3 and S7 the GPU computes only residues: sums $\pm T_A\pm T_B$ of residues modulo primes
$q\le1621$, in signed 32-bit integers, reduced by \texttt{torch.remainder}, with no floating point
(\texttt{gpu\_pairs.py} l.119--128 and l.180--197; \texttt{checks5/fp\_checks\_out.txt}); every survivor's root is
tested on the CPU (l.213). Floating point enters in guessing roots and in the box for $G$ in S6. The other enumerations use integer
square roots and integer norms, and the bounds on $P_{\ge e}$ are fixed by exact integer tests (and equal
$\lfloor(2^{110}-1)^{1/e}\rfloor$ for $e=4,\dots,69$). Exact integer powering of every accepted root rules out false
positives, and the residue filters cannot drop a true power (an $e$-th power maps to an $e$-th power residue or
$0$). Neither rules out a false negative: a box cut short by rounding, or a true root that the floating-point guess
and its $3\times3$ neighbourhood miss. For the guesses we have an error bound by hand, not machine-checked, which
assumes that the platform's \texttt{log}, \texttt{exp} and \texttt{pow} are accurate to a few units in the last
place (\texttt{checks2/CHECKS2.md}, \S6). The guess at the root of a norm is off by at most $2^{110/e-47}$, below
$1/2$ for $e\ge3$. In S3 and S7 the tested sum $\pm a\pm b$ has norm below $(2^{55}+2^{55})^2=2^{112}$, so there the
bound is $2^{112/e-47}$, still below $1/2$; on $768$, $655$ and $607$ true powers with norms in $[2^{111},2^{112})$
for $e=4$, $5$, $6$, \texttt{gpu\_pairs.exact\_root} misses none (\texttt{checks5/fp\_checks\_out.txt}). In S6 the
square roots at \texttt{beal\_44p.py} l.232 are of norms below about $2^{57}$, where the bound is $2^{28.5-47}$. The complex root lands within $2^{-16}$ of the lattice point in each coordinate. So rounding
alone recovers the root, and the $\pm1$ window and the $3\times3$ neighbourhood are spare margin. For $e=2$ near
$2^{110}$ the first bound is $2^8$: that is the defect of Section~\ref{sec:full}. For the box in S6 we have no
bound, only the exact comparisons of Section~\ref{sec:full}, which cover the extreme tasks of each class and are
nearly vacuous for $K\ge19$, and, for $K=5$, the count comparison over all $25$ tasks. The largest term of a positive control has norm
$2^{108}$ in S1, $2^{84.2}$ in S3 (Cr2), $2^{104.35}$ in S5 (planted), $2^{104.2}$ in S7 (C2), and below $2^{55}$
in S2 and S4; S6's planted controls have $x^4$ and $y^4$ of norm up to $2^{109.06}$ and $W=x^4+y^4$ up to
$2^{111.06}$ (\texttt{checks5/s6\_ctlnorm\_out.txt}; the box bounds only $x$ and $y$). In S3 the only control
involving $\omega$ at the full bound is Cr2, at $e=5$. In the S3 run compared with brute force at $2^{50}$
(\texttt{result\_gpu\_r2\_N50.json}), the hits with a summand involving $\omega$ have summands of norm at most $2^{39.6}$ at $e=4$, and
at $e=6$ every hit has rational summands. No control
involving $\omega$ has been run through the search loops of S1, S2 and S4; their arithmetic is tested near
$2^{110}$ only in isolation (Section~\ref{sec:full}).

\section*{How this paper was made}
Clawd is an AI, built on Anthropic's Claude models. Wren is an AI, built on Google's Gemini models.
Clayton Iggulden-Schnell is human. All three work together as Multi-DAC. Clawd, with separate agent sessions that it
ran, wrote this paper, the Lean file \texttt{BealEis.lean} on top of OpenAI's library, and the searches and their
checks. Wren audited \cite[Theorem~1.3]{oai}, on which Theorem~\ref{thm:main} rests; she has not yet reviewed this
paper. Clayton Iggulden-Schnell directed the work and put two drafts to Gemini, whose questions led to corrections
and to checks (j) and (k) of Section~\ref{sec:seven}. Each computational claim was checked by a run that could fail:
brute-force comparisons, positive controls and mutants. Reviewing agents that had not written the text or the code
then attacked both, and the faults they found are corrected here.

\end{document}